\documentclass[11pt,a4paper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=31mm,top=28mm,bottom=29mm]{geometry}
\usepackage{microtype}
\usepackage[hidelinks,pdftitle={Frequent elements in union-closed families after revealing the other coordinates},pdfauthor={},pdfcreator={},pdfproducer={}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\newcommand{\F}{\mathcal F}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}

\newcommand{\ind}{\mathbf 1}

\newcommand{\tr}{\mathcal H}

\allowdisplaybreaks[2]
\begin{document}
\begin{center}
{\Large\bfseries Frequent elements in union-closed families\\[3pt]
after revealing the other coordinates\par}
\end{center}

\begin{abstract}
Let $X$ be uniform on a union-closed family of size $m$, and let $d$
be the mean number of strict steps in a longest chain from $X$ to
the top. For $L\ge0$, retain the coordinates with frequency greater
than $1/2+L/\log m$. We prove that their conditional entropy given
all other coordinates is at least
$\log\log m-\rho d-2L-O(1)$, with an explicit constant $\rho<1/3$.
The proof compares the mass of small balls in a weighted Hamming
distance with the entropy of unions of two and three samples.
For general families we also prove a linear conditional entropy
bound at a fixed frequency strictly above $(3-\sqrt5)/2$.
This answers the intermediate question following Example 4.3 of
Das and Wu. The general half-frequency conjecture remains outside
these results.
\end{abstract}

\section{Introduction}

A family $\F$ is union-closed if $A\cup B\in\F$ whenever $A,B\in\F$.
Frankl's conjecture asks whether every finite union-closed family of
finite sets with nonempty union has an element in at least half its
members. The existence of several frequent elements is a different
question. For example, duplicating a single column of the incidence
matrix can increase the number of frequent elements without creating
any additional choices for a random member.

Here $m=|\F|\ge2$, $U=\bigcup\F$, and $X$ is a uniform member.
The family may contain the empty set. Write $p_i=\Prob(i\in X)$.
For a threshold $u$ define
\[
 J(u)=\{i\in U:p_i>u\},\qquad
 \tr(u)=H(X\cap J(u)\mid X\setminus J(u)).
\]
All entropies and logarithms use base $e$. Put $M=\log m$.
If $T=X\setminus J(u)$ and $n(t)$ counts the members inducing $t$,
uniformity gives
\begin{equation}\label{eq:fiber}
 \tr(u)=\sum_t\Prob(T=t)\log n(t)=M-H(T).
\end{equation}
Thus $\exp(\tr(u))$ is the geometric mean size of the fibers seen by a
random member. A large value forces several frequent columns to vary
even when the entire pattern on the other columns has been specified.
It does not imply that every fiber is large.

Since $\F$ is finite and union-closed, $U\in\F$. Define
\[
 c(A)=\max\{r:A=A_0\subsetneq A_1\subsetneq\cdots\subsetneq A_r=U,
                       \ A_j\in\F\},\qquad d=\E c(X).
\]
We call $c(A)$ the coheight of $A$. It counts strict steps.
Use $h(t)=-t\log t-(1-t)\log(1-t)$ with $0\log0=0$, and put
\begin{equation}\label{eq:rho}
 \rho=\max_{0<x<1}\left(2h(x)-\frac{h(x^2)}{x}\right).
\end{equation}

\begin{theorem}\label{thm:main}
There is an absolute constant $C$ such that for every finite union-closed
family as above and every $L\ge0$,
\begin{equation}\label{eq:main}
 \tr(1/2+L/M)\ge \log M-\rho d-2L-C.
\end{equation}
The maximum in \eqref{eq:rho} exists, is unique and is less than $1/3$.
\end{theorem}

In particular, if $d\le(1/\rho-\varepsilon)\log\log m$ for fixed
$0<\varepsilon<1/\rho$, take $L=(\rho\varepsilon/4)\log\log m$
for $m$ large. Then
\[
 \tr\left(\frac12+\frac{\rho\varepsilon\log\log m}{4\log m}\right)
 \ge \frac{\rho\varepsilon}{2}\log\log m-C.
\]
If there are $k$ distinct incidence columns in $J(u)$, the trace on
them has at most $2^k$ values and hence $\tr(u)\le k\log 2$.
The number of distinct strict majorities therefore grows in this range.
For bounded $d$ a stronger counting result is given in
Section~\ref{sec:count}.

Our second theorem concerns arbitrary union-closed families.
Let $u_*=(3-\sqrt5)/2$.

\begin{theorem}\label{thm:gold}
There exist absolute constants $\delta,\eta>0$ such that
\[
                    \tr(u_*+\delta)\ge\eta\log m
\]
for every family in the introduction.
\end{theorem}

Consequently at least $\eta\log_2 m$ distinct incidence columns
have frequency greater than $u_*+\delta$. This gives the improvement
by a positive constant asked for after Example 4.3 in
Das and Wu \cite[Section 4]{daswu}. Their Conjecture 4.2 asks for
the asymptotic lower bound $1/2-o(1)$ for the $k$th frequency for
each fixed $k$. Theorem~\ref{thm:main} gives a strict improvement
over one half in the coheight range above. Theorem~\ref{thm:gold}
works without a coheight assumption, at a lower threshold.

\subsection{Relation to earlier work}

Gilmer \cite{gilmer} introduced the comparison between the entropy
of a random member and that of an independent union. The
golden-ratio bound uses a binary entropy inequality of Boppana
\cite{boppana}. Sawin \cite[Section 2]{sawin} proposed adding a second
experiment with dependent inputs. Cambie \cite{cambie} and Liu
\cite{liu} developed quantitative improvements. Das and Wu
\cite[Theorems 1.4 and 1.5]{daswu} proved Nagel's bound for $k\ge2$
and an asymptotic estimate up to $u_*$ for the $k$th frequency.

Theorem~\ref{thm:gold} uses Sawin's two experiments. We give an analytic
stability argument in which both experiments have the same coordinate
marginals. The central point for the application is a uniform
multiplicative entropy gain for arbitrary input laws on subsets.
A projection of a uniform member need not be uniform. We also state
precisely how stronger numerical estimates for other input laws
transfer to the conditional entropy in \eqref{eq:fiber}.
The analytic proof does not depend on an external numerical certificate.

Theorem~\ref{thm:main} uses only independent inputs. We use the
deficit expansion recorded by Peng \cite[Section 2.1]{peng}.
The argument compares an input law with its restrictions to arbitrary
events. For such restrictions a nearly tight two-input bound and a
three-input bound cannot both hold if the restriction lies in a small
ball. This observation will imply a logarithmic lower bound on a sum
of coordinate losses, without any hypothesis on coheight.

There are exact results for small heights, with height counted in
members of a chain. Tian \cite{tian} proves the strict majority assertion
at height at most four for families of nonempty sets. For the
height-five case see Fischetti \cite{five} and the prior-work notice
there crediting Haoran Wang, S.~Shimizu, S.~Rehwaldt and Hanyu Wang.
A distinct local hypothesis in \cite{local} involves the height of
the subfamily disjoint from a three-element member.
Our large-family results do not give exact cutoffs at those heights.

\section{The entropy of an independent union}\label{sec:loss}

Fix any order of $U$. We use a law $\mu$ on $\F$, with $Q$ reserved
for the uniform law. The random variable $X_i$ is the membership
indicator at $i$ and $X_{<i}$ denotes its history. Put
\[
 a_i^\mu=\Prob_\mu(X_i=0\mid X_{<i}),\quad q_i^\mu=\E_\mu a_i^\mu,
 \quad h_i^\mu=\E_\mu h(a_i^\mu).
\]
Only histories of positive probability matter. The entropy chain rule
gives $\sum_i h_i^\mu=H(\mu)$. When the superscript is absent, the law
is $Q$, so $q_i=1-p_i$ and $\sum_i h_i=M$. We use the dot to denote
summation over coordinates, for instance $q^\mu\cdot h^\nu=\sum_i q_i^\mu h_i^\nu$.

\subsection{A nonnegative expansion}

For $0\le x\le1$ define the square-summable sequence
\[
       \phi_j(x)=\frac{x(1-x^j)}{\sqrt{j(j+1)}}\qquad(j\ge1).
\]
Each entry is nonnegative and concave, and $\phi(0)=\phi(1)=0$.
The identity in Peng \cite[equation (4)]{peng} takes the form
\begin{equation}\label{eq:kernel}
 y h(x)+x h(y)-h(xy)=\langle\phi(x),\phi(y)\rangle .
\end{equation}
Indeed the terms involving $\log x$ and $\log y$ cancel. In the
remaining terms use
\[
 -(1-t)\log(1-t)=t-\sum_{j\ge1}\frac{t^{j+1}}{j(j+1)} .
\]
Since $\sum_{j\ge1}1/(j(j+1))=1$, expansion of the inner product
gives \eqref{eq:kernel}, with uniform convergence up to the endpoints.

Define
\[
 b_i^\mu=\E_\mu\phi(a_i^\mu),\qquad
 R_{\mu\nu}=\sum_i\langle b_i^\mu,b_i^\nu\rangle,\qquad R=R_{QQ}.
\]
All inner products and norms here are in real $\ell^2$. We shall use
both nonnegativity of the entries and their concavity.

\begin{lemma}\label{lem:pair}
For independent inputs of laws $\mu,\nu$ on $\F$, write $\mu\vee\nu$
for the law of their union. Then
\[
       M\ge H(\mu\vee\nu)\ge
       q^\mu\cdot h^\nu+q^\nu\cdot h^\mu-R_{\mu\nu}
       =:\mathcal L(\mu,\nu).
\]
For $k\ge2$ independent inputs of common law $\mu$, their union $Z_k$
satisfies
\begin{equation}\label{eq:k}
 M\ge H(Z_k)\ge k\sum_i(q_i^\mu)^{k-1}h_i^\mu
  -\binom{k}{2}\sum_i(q_i^\mu)^{k-2}\|b_i^\mu\|^2 .
\end{equation}
\end{lemma}
\begin{proof}
The upper bounds follow from closure. The histories of the inputs
determine the history of the output. Conditioning the next output bit
on all input histories can therefore only lower its conditional entropy.
Its conditional omission probability is the product of the conditional
omission probabilities of the inputs. For two inputs, taking expectations
in \eqref{eq:kernel} gives the claim by independence.

For the general case, entrywise,
\[
 \phi_j(xy)\le y\phi_j(x)+x\phi_j(y),
\]
because $1-x^jy^j\le(1-x^j)+(1-y^j)$. Iteration gives
$\phi_j(\prod_t x_t)\le\sum_t\phi_j(x_t)\prod_{r\ne t}x_r$.
Applying \eqref{eq:kernel} successively now gives
\begin{align*}
 h\left(\prod_t x_t\right)
 &\ge \sum_t h(x_t)\prod_{r\ne t}x_r\\
 &\quad-\sum_{t<u}\langle\phi(x_t),\phi(x_u)\rangle
                   \prod_{r\ne t,u}x_r .
\end{align*}
In the induction step the old error is multiplied by the new
probability and the new inner product contributes just the pairs
with the last index. Substitution at each history and independence
give \eqref{eq:k}.
\end{proof}

\subsection{Conditioning the input law}

Let a finite label $V$ partition the members, with positive cell
probabilities $\alpha_v$ and conditional laws $\mu_v$ under $Q$.
Put $\bar h=\sum_v\alpha_v h^{\mu_v}$ and
$\bar b_i=\sum_v\alpha_v b_i^{\mu_v}$. Then
\begin{equation}\label{eq:conditioning}
 \bar h_i\le h_i,\qquad
 \sum_i(h_i-\bar h_i)=H(V),\qquad
 0\le \bar b_i\le b_i \quad\text{entrywise}.
\end{equation}
In fact the omission probability given the original history is the
conditional mean of the omission probability given that history and
$V$. Use concavity of $h$ and of each $\phi_j$, then use the chain
rule and the fact that $V$ is a function of the input.
In particular, for an event $A$ of mass $\alpha>0$ with conditional
law $Q_A$,
\begin{equation}\label{eq:cell}
 \alpha h_i^{Q_A}\le h_i,\qquad
 \alpha R_{Q_A Q}\le R,\qquad \alpha^2R_{Q_A Q_A}\le R .
\end{equation}
The last two inequalities use nonnegative entries. A bound on norms
alone would not give the averaging identity used below.

\section{A lower bound for every coordinate order}

Define
\begin{equation}\label{eq:KG}
 G=\sum_i(1/2-q_i)_+ h_i,\qquad K=R+2G,\qquad
 W(S)=\sum_{i\notin S} h_i ,
\end{equation}
where $x_+=\max(x,0)$. The quantity $W(S)$ is the weight of the
coordinates omitted by $S$ when each coordinate is weighted by the
entropy it contributes in the chosen order. It satisfies $0\le W\le M$.
All weights remain fixed when we change the law at which $W$ is evaluated.

\begin{theorem}\label{thm:K}
For every choice of order and every finite union-closed family of
size $m\ge2$,
\begin{equation}\label{eq:K}
                 K\ge \log M-C
\end{equation}
with an absolute constant $C$.
\end{theorem}

For orientation let $P=Q\vee Q$. Lemma~\ref{lem:pair} gives
\[
 D_{\rm KL}(P\Vert Q)=M-H(P)
      \le M-2\E_Q W+R\le K
\]
because $\E_Q W=q\cdot h\ge M/2-G$. To prove
Theorem~\ref{thm:K}, we shall force a large relative entropy using
the change in $W$ under union. The main issue is to control the
probability that the union omits nearly as much weight as one input.

\subsection{An estimate for one restricted input}

For an event $A$ of $Q$-mass $\alpha>0$, put
$P_A=Q_A\vee Q$. This is the law obtained by restricting the first
input. It is generally different from conditioning the output to
lie in $A$.

\begin{lemma}\label{lem:tilt}
For any such event,
\begin{equation}\label{eq:tilt}
 \E_Q[(W-M/2)\ind_A]+\alpha D_{\rm KL}(P_A\Vert Q)
       \le R+G+\frac{\alpha}{2}\log(1/\alpha).
\end{equation}
In particular,
\begin{align}
 \E_Q(W-M/2)_+&\le R+G+1/(2e),\label{eq:upper}\\
 \E_Q(M/2-W)_+&\le K+1/(2e).\label{eq:lower}
\end{align}
\end{lemma}
\begin{proof}
The restricted input is uniform on $\alpha m$ members. By
Lemma~\ref{lem:pair},
\[
 H(P_A)\ge \E_{Q_A} W+\tfrac12(M+\log\alpha)
       -\sum_i(1/2-q_i)_+ h_i^{Q_A}-R_{Q_A Q}.
\]
Multiply by $\alpha$ and use \eqref{eq:cell}. Substituting
$H(P_A)=M-D_{\rm KL}(P_A\Vert Q)$ and collecting terms gives
\eqref{eq:tilt}. Choose $A=\{W>M/2\}$ and drop the nonnegative
divergence to obtain \eqref{eq:upper}, since
$\alpha\log(1/\alpha)\le1/e$. For a null event the bound is immediate.
Finally use $\E_Q(W-M/2)\ge-G$ to get \eqref{eq:lower}.
\end{proof}

\subsection{A bound for the mass of a ball}

Give subsets of $U$ the weighted Hamming distance
\[
       \Delta(S,T)=\sum_{i\in S\triangle T} h_i .
\]
It may be zero for distinct sets. This causes no difficulty since
the argument only uses individual coordinate disagreements.

\begin{lemma}\label{lem:ball}
For any $S\subseteq U$ and $t\ge0$,
\[
 Q\{T:\Delta(S,T)\le tM\}
       \le 6t+\sqrt{\frac{9K+6\log 2}{M}} .
\]
\end{lemma}
\begin{proof}
Call the ball $A$, assume its mass $\alpha$ is positive and partition
the family by the label $V=\ind_A$, omitting any null cell.
Use the notation of \eqref{eq:conditioning} and take two independent
labels with the same law. The average of the pair lower bounds is
\begin{align*}
 \sum_{v,w}\alpha_v\alpha_w\mathcal L(\mu_v,\mu_w)
   &=2q\cdot\bar h-\sum_i\|\bar b_i\|^2\\
   &\ge 2q\cdot h-2H(V)-R\\
   &\ge M-K-2\log 2 .
\end{align*}
The first line follows by bilinearity and
$\sum_v\alpha_v q^{\mu_v}=q$. For the second, $q_i\le1$ and
the entries of $\bar b_i$ lie between zero and those of $b_i$.
Each summand before weighting is at most $M$ by closure.
Thus the deficit $M-\mathcal L(Q_A,Q_A)$ costs at most
$(K+2\log 2)/\alpha^2$. Write $s_i=q_i^{Q_A}$ and $e_i=h_i^{Q_A}$.
As $R_{Q_A Q_A}\ge0$, this implies
\begin{equation}\label{eq:first}
           \sum_i s_i e_i\ge
               \frac M2-\frac{K+2\log 2}{2\alpha^2}.
\end{equation}
For three independent inputs drawn inside the ball,
\eqref{eq:k} and \eqref{eq:cell} instead give
\begin{equation}\label{eq:second}
           \sum_i s_i^2 e_i\le \frac M3+\frac R{\alpha^2}.
\end{equation}
Subtracting,
\begin{equation}\label{eq:spread}
 \sum_i s_i(1-s_i)e_i\ge
              \frac M6-\frac{3K/2+\log 2}{\alpha^2}.
\end{equation}

On the other hand $s_i(1-s_i)$ is bounded by the probability that
a conditional sample differs from the center at $i$, whether or not
the center contains $i$. Since $\alpha e_i\le h_i$,
\[
 \alpha\sum_i s_i(1-s_i)e_i
       \le \E_{Q_A}\Delta(S,X)\le t M.
\]
Combining with \eqref{eq:spread} gives
$\alpha^2\le6t\alpha+(9K+6\log 2)/M$. The result follows by solving
this quadratic inequality.
\end{proof}

Both estimates on the ball are needed. A lower bound for the
entropy of the union within a cell would not by itself give
\eqref{eq:first}. We averaged the actual lower bounds
$\mathcal L$, each of which has the same upper bound $M$.
The third sample then distinguishes the first and second moments
of the omission probabilities.

\subsection{Small deficits under the union law}

Put $D(S)=(M/2-W(S))_+$, a nonnegative function on subsets.
The identity
\[
  \Delta(X,Y)=W(X)+W(Y)-2W(X\cup Y)
\]
gives a direct application of the ball bound. If $D(X\cup Y)\le tM$
and both input weights are at most $M/2+tM$, their distance is at most
$4tM$. For independent $Q$-inputs, condition on $X$ and use
Lemma~\ref{lem:ball} for $Y$. The other two events are bounded by
Markov's inequality and \eqref{eq:upper}. Thus for $t>0$,
\begin{equation}\label{eq:antic}
 P\{D\le tM\}
 \le 24t+\sqrt{\frac{9K+6\log 2}{M}}+\frac{2K+1/e}{tM}.
\end{equation}
This is useful down to $t=M^{-1/2}$ when $K\le\log M$. A single
choice of $t$ would lose a factor at the next step. We integrate
the inequality over a range of thresholds.

\begin{proof}[Proof of Theorem~\ref{thm:K}]
It suffices to treat $M$ larger than an absolute constant and
$K\le\log M$. In all other cases the conclusion holds by increasing
$C$ if necessary. Define
\[
 B=\{D>\sqrt M\},\qquad A=\F\setminus B,\qquad
 \alpha=Q(A),\qquad u=\E_Q[D\ind_B].
\]
By \eqref{eq:lower},
$1-\alpha\le(K+1/(2e))/\sqrt M$, so $\alpha>0$ for large $M$.
Since $\E_Q(W-M/2)\ge-G$ and $W-M/2=-D$ on $B$,
\eqref{eq:tilt} implies
\begin{equation}\label{eq:cost}
             u+\alpha D_{\rm KL}(P_A\Vert Q)\le K+1/(2e).
\end{equation}

Consider $f(S)=\log(1+D(S)\ind_B(S))$. For large $M$ we have
$0\le f\le\log M$. We claim
\begin{equation}\label{eq:integral}
                     \E_P[\log M-f]\le C_0
\end{equation}
for an absolute constant $C_0$. Indeed, if
$0\le y\le\tfrac12\log M$ and $\log M-f>y$, then $D\le M e^{-y}$.
This holds on $A$ by the cutoff and on $B$ by exponentiation.
For the remaining interval up to $\log M$ the event implies
$D\le\sqrt M$. Integrating the tail probability and using
\eqref{eq:antic} gives the explicit upper bound
\[
 24+(\log M)\sqrt{\frac{9K+6\log 2}{M}}
 +\frac{2K+1/e}{\sqrt M}
 +\frac{\log M}{2}\,\frac{24+2K+1/e}{\sqrt M}.
\]
Here the constant $24$ bounds the integral of $24e^{-y}$.
Every other term is bounded since $K\le\log M$.
This proves \eqref{eq:integral}.

The nonnegative measure $\alpha P_A$ is dominated by $P$, by mixing
over the first input. Hence
$\alpha\E_{P_A}f\ge\alpha\log M-C_0$.
For any law $\nu$ on $\F$ one has
\[
 D_{\rm KL}(\nu\Vert Q)\ge \E_\nu f-\log\E_Q e^f .
\]
This follows from nonnegativity of the divergence of $\nu$ from
the probability law proportional to $e^f Q$. Here $\E_Q e^f=1+u$.
Use this test in \eqref{eq:cost} to obtain
\[
 K+1/(2e)\ge
      \alpha\log M-C_0+u-\alpha\log(1+u).
\]
Since $u\ge\log(1+u)$ and $\alpha\le1$, the last two terms
have nonnegative sum. We have also shown that
\[
 (1-\alpha)\log M\le(K+1/(2e))(\log M)/\sqrt M=O(1).
\]
This proves \eqref{eq:K}.
\end{proof}

The restriction to $A$ in \eqref{eq:cost} retains the term $u$.
Testing the unrestricted union law with the same function would
leave the loss $\log(1+u)$, which the first-moment estimate alone
does not bound by a constant.

\section{Coheight, conditional traces and distinct columns}\label{sec:count}

We now bound $R$ above. In this section the only distribution
on the input is $Q$. Write
\[
        r_i=\E_Q[a_i\ind_{\{a_i<1\}}].
\]
This is the probability of an omission when the coordinate was still
undecided by the preceding history.

\begin{lemma}\label{lem:scan}
For every order,
\[
  \sum_i r_i\le d,\qquad R\le
            \sum_i\min\{r_i^2,\rho r_i\}.
\]
\end{lemma}
\begin{proof}
For each realized history, the union of all compatible members has
that same history. It is the largest compatible member, by closure.
Extending a history can only decrease this maximum. If a zero occurs
while a one was possible, the maximum strictly decreases. The successive
maxima run from $U$ down to $X$. Their strict decreases number at
most $c(X)$. Take expectations to obtain the first inequality.

The $j$th entry of $b_i$ is at most $r_i/\sqrt{j(j+1)}$ by forced
vanishing at $a_i=1$. Thus $\|b_i\|^2\le r_i^2$. By Cauchy--Schwarz
and \eqref{eq:kernel},
\[
 \|b_i\|^2\le r_i\,\E_Q\left[
    \frac{\|\phi(a_i)\|^2}{a_i}\ind_{\{0<a_i<1\}}\right]\le \rho r_i,
\]
where the quotient is defined as zero at zero.
Indeed $\|\phi(x)\|^2=2xh(x)-h(x^2)$.
\end{proof}

\begin{proposition}\label{prop:rho}
The function $f(x)=2h(x)-h(x^2)/x$ has a unique maximum in $(0,1)$
at the unique solution there of
\[
       2\log(1-x)=(1+x^{-2})\log(1-x^2).
\]
Its maximum is strictly below $1/3$.
\end{proposition}
\begin{proof}
Expanding the logarithms and collecting terms gives
\[
 f(x)=x(1-x)\sum_{k\ge1}\frac{x^{2k-2}}{k(2k-1)}.
\]
For example this follows by expanding
$f(x)=(1-x)^2\log(1-x)/x+(1-x^2)\log(1+x)/x$.
The coefficient sum is $2\log 2$ by subtracting even from odd
reciprocals in the alternating harmonic series. Thus $f$ extends
continuously by zero at both ends and is positive in between.
Differentiation gives the stated critical-point equation and
\[
 f''(x)=\frac{2}{x(1+x)}+\frac{2}{x^3}\log(1-x^2)<0,
\]
where $\log(1-x^2)<-x^2$. Hence the maximum is unique.
As $2\log2<3/2$, outside $[1/3,2/3]$ the product is less than
$(2/9)(3/2)=1/3$. Inside that interval the series is at most
$1+(2\log2-1)(2/3)^2<11/9$, and $x(1-x)\le1/4$.
\end{proof}

The constant $\rho$ cannot be decreased in the single-coordinate
inequality $\|b_i\|^2\le\rho r_i$ for arbitrary constant forecasts.
One may even approximate such a forecast at the first coordinate
of a uniform chain by choosing the point's entry position.
This says nothing about simultaneous equality in all coordinates.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Put $J=J(1/2+L/M)$. Order the coordinates outside $J$ first.
There $(1-2q_i)_+\le2L/M$, so their contribution to $2G$ is at
most $2L$. On $J$ the multiplier is at most one. The chain rule
now gives exactly
\[
 \sum_{i\in J}h_i=H(X\cap J\mid X\setminus J).
\]
Use Theorem~\ref{thm:K} and Lemma~\ref{lem:scan}, followed by
Proposition~\ref{prop:rho}.
\end{proof}

\begin{corollary}\label{cor:count}
Fix $D\ge1$ and $0\le\theta<1/2$. In a family with $d\le D$,
at least $c_{D,\theta}(\log m)^{(1-2\theta)/D}$ distinct columns
have frequency greater than $1/2+\theta\log\log m/\log m$,
for all sufficiently large $m$. Here $c_{D,\theta}>0$.
\end{corollary}
\begin{proof}
Keep the same order of blocks as above, with $L=\theta\log M$.
In the last block put one representative of each of its $k$ distinct
columns first. All duplicates then have zero conditional entropy.
For a representative,
\[
 h_i=\E h(a_i\ind_{\{a_i<1\}})\le h(r_i)
       \le r_i\log(e/r_i).
\]
The first equality holds since $h(0)=h(1)=0$. The last inequality
follows from $-(1-r)\log(1-r)\le r$. By concavity, if the $r_i$
over the representatives sum to $r$, then the total conditional
entropy is at most $r\log(ek/r)$. For large $m$, Theorem~\ref{thm:main}
already forces $k\ge D$ and $r>0$. Since $r\le d\le D$ and
$t\log(ek/t)$ increases up to $k$, we obtain
\[
       D\log(ek/D)\ge(1-2\theta)\log M-\rho D-C.
\]
Rearrangement gives the result.
\end{proof}

\section{An unrestricted result for frequent elements}\label{sec:gold}

We turn to families with no coheight assumption. The proof has two
parts. First we make explicit the stability step in Sawin's coupling
argument \cite[Section 2]{sawin}. Then we apply the gain to the law
obtained by deleting the frequent coordinates. We state the
one-variable input and its equality case, since stability requires
control even when the mean entropy of a forecast tends to zero.

\subsection{The independent comparison close to equality}

Write $\tau=(\sqrt5-1)/2$, so $1-\tau=u_*=\tau^2$ and
$\lambda=1/\tau=1+\tau$. Recall $f$ from Proposition~\ref{prop:rho}.
For $0<x<1$ the sharp binary inequality of Boppana
\cite{boppana} is
\begin{equation}\label{eq:bop}
 h(x^2)\ge\lambda x h(x),\qquad
 \frac{f(x)}{h(x)}\le 2-\lambda ,
\end{equation}
with equality exactly at $x=\tau$.
For completeness, here is the root count from that proof.
For $F(x)=h(x^2)-\lambda xh(x)$, differentiation gives
\[
 F'''(x)=
 \frac{-\lambda x^3-4x^2+3\lambda x+2\lambda-4}
             {x(1-x^2)^2}.
\]
The cubic numerator is negative at zero and tends to positive infinity
as $x\to-\infty$. Thus $F'''$ has at most two zeros in $(0,1)$,
counting multiplicity. One has $F(0)=F(1)=0$, $F'(0+)=0$
and $F(\tau)=F'(\tau)=0$. For the last derivative use
$1-\tau=\tau^2$ and $h'(x)=\log((1-x)/x)$.
Rolle's theorem gives a zero of $F'$ on either side of $\tau$,
besides its zeros at zero and $\tau$. An additional zero of $F$ in
the interior or a higher multiplicity at $\tau$ would give at
least five zeros of $F'$ counting multiplicities, then at least
four of $F''$ and three of $F'''$ in the interior. Thus $\tau$ is
a double zero and the sole interior zero. Near zero,
$F(x)\sim(2-\lambda)x^2\log(1/x)>0$, proving \eqref{eq:bop}.
Furthermore $f(x)/h(x)$ extends by zero at both ends, since the
series in Proposition~\ref{prop:rho} bounds $f(x)$ by
$(2\log 2)x(1-x)$.

For any random variable $A\in[0,1]$, put
\[
 q=\E A,\qquad H_0=\E h(A),\qquad I=\E h(AA'),
\]
where $A'$ is independent with the same law.
From \eqref{eq:kernel}, the triangle inequality, Cauchy--Schwarz
and \eqref{eq:bop},
\begin{equation}\label{eq:cs}
 2qH_0-I=\|\E\phi(A)\|^2
     \le(\E\sqrt{A f(A)})^2
     \le q\,\E f(A)\le(2-\lambda)qH_0 .
\end{equation}
In particular $I\ge\lambda q H_0$.

\begin{lemma}\label{lem:stable}
Consider a sequence of such laws with $H_0>0$,
$q\ge\tau-o(1)$ and $I/H_0\le1+o(1)$. Then $A$ converges
in probability to $\tau$.
\end{lemma}
\begin{proof}
By \eqref{eq:cs}, $q\to\tau$ and $I/H_0\to1$.
Both extreme quantities in \eqref{eq:cs}, divided by $H_0$,
tend to $(2-\lambda)\tau>0$. Therefore
\[
 \frac{\E f(A)}{H_0}\longrightarrow 2-\lambda,\qquad
 \frac{\E\sqrt{A f(A)}}{\sqrt{q\,\E f(A)}}\longrightarrow1.
\]
Consider first the probability measure with density $h(A)/H_0$
relative to the original law. Under this measure the expectation of
$f(A)/h(A)$ tends to its unique maximum. By compactness and continuity,
the mass outside any neighborhood of $\tau$ tends to zero. The same
holds with density $f(A)/\E f(A)$ by \eqref{eq:bop} and the first limit.

The second limit says that the square roots of the two densities
$f(A)/\E f(A)$ and $A/q$ have squared $L^2$ distance tending to zero.
The densities themselves then have $L^1$ distance tending to zero,
by factoring their difference and applying Cauchy--Schwarz.
Thus the probability measure with density $A/q$ concentrates at
$\tau$ too. In particular $\E A^2/q\to\tau$. Since $q\to\tau$,
$\E(A-\tau)^2\to0$. This last change of measure prevents a sequence
with $H_0\to0$ from escaping through the endpoints.
\end{proof}

\subsection{Using a second coupling}

For $x,y\in[0,1]$ denote by $r(x,y)$ the point nearest to $1/2$
in the interval
\[
             [\,\max(0,x+y-1),\ \min(x,y)\,].
\]
This interval consists of all possible probabilities of a simultaneous
omission for two bits with omission probabilities $x,y$.
Indeed the four cell masses can be taken to be
$r,x-r,y-r,1-x-y+r$. This is the local entropy-maximizing choice
in Sawin's second experiment. At $(\tau,\tau)$ the interval contains
$1/2$ in its interior.

\begin{lemma}\label{lem:mix}
There are absolute constants $\delta>0$, $0<\gamma<1$ and $\xi>0$
with the following property. For any law of $A$ with $q\ge\tau-\delta$
and any pair $(B,C)$ whose two marginals equal that law,
\[
        (1-\gamma) I+\gamma\,\E h(r(B,C))
                         \ge (1+\xi)H_0.
\]
\end{lemma}
\begin{proof}
The case $H_0=0$ is immediate. Fix a number $b>0$ with
$1+b<\log 2/h(\tau)$. There is an $a>0$ such that
\[
 q\ge\tau-a,\quad I/H_0\le1+a
       \quad\Longrightarrow\quad
       \E h(r(B,C))\ge(1+b)H_0
\]
for all couplings. Otherwise take failures with $a\downarrow0$.
Lemma~\ref{lem:stable} forces both marginals to concentrate at $\tau$.
By the union bound the pair concentrates at $(\tau,\tau)$, whatever
its dependence. The two relevant entropy expectations therefore
tend to $\log 2$ and $h(\tau)$, a contradiction.

Choose $\gamma>0$ small enough that
$(1-\gamma)(1+a)\ge1+a/2$. Choose $0<\delta\le a$ so small that
$(1-\gamma)\lambda\delta\le\gamma b/2$.
If $I/H_0>1+a$, the independent term alone suffices.
Otherwise combine $I/H_0\ge1-\lambda\delta$ with the preceding
coupling estimate. The conclusion holds with
$\xi=\min(a/2,\gamma b/2)$.
\end{proof}

\begin{proposition}\label{prop:gain}
Let $Y$ be any random subset supported on a finite union-closed
family $\mathcal S$. Suppose each membership probability is at most
$u_*+\delta$ for the constant in Lemma~\ref{lem:mix}. Then
\[
                     (1+\xi)H(Y)\le\log|\mathcal S|.
\]
\end{proposition}
\begin{proof}
Form one pair of independent copies of $Y$. Separately form a pair
of copies successively, using the following rule. At the next bit
compute each copy's conditional omission probability from its own
history under the prescribed law of $Y$. Given the pair of histories,
choose the next two bits with the four probabilities displayed above.
Their marginals are the prescribed conditional laws for every pair
of histories, so by induction each completed row has law $Y$.
Histories of zero marginal probability never occur.

At coordinate $i$, take $A$ to be the conditional omission probability
for a single row. The independent pair contributes at least $I$ to
the entropy of its union, by conditioning on both histories. The other
pair contributes at least $\E h(r(B,C))$, where $B,C$ are the two
conditional probabilities in this second construction. Each has the law
of $A$, but they may be dependent. The mean $q$ is at least
$1-u_*-\delta=\tau-\delta$. Apply Lemma~\ref{lem:mix} and sum over
coordinates. The weighted average of the two union entropies is at
least $(1+\xi)H(Y)$. Each union is supported on $\mathcal S$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:gold}]
Delete $J=J(u_*+\delta)$ from each member, obtaining the
union-closed image $\mathcal S$ and the projected random set
$Y=X\setminus J$. All its membership probabilities meet the required
bound, and $|\mathcal S|\le m$. Proposition~\ref{prop:gain}
and \eqref{eq:fiber} give
$\tr(u_*+\delta)\ge M-M/(1+\xi)$.
Take $\eta=\xi/(1+\xi)$.
\end{proof}

\section{Transferring estimates for equal marginals}\label{sec:transfer}

We give a version that separates the task of obtaining a numerical
constant from the deduction about many frequent elements. The
equalization step follows the common-mask construction in
Long \cite[Section 2]{long}. The entropy conclusion below keeps track
of the mass lost by projection and by diluting a law with the empty set.

Fix $0<q,\alpha<1$. Suppose the following estimate holds for all
finite union-closed supports $\mathcal S$ and all laws of $Y$ on them:
\begin{equation}\label{eq:uniform}
 \Prob(i\notin Y)=q\text{ for every ground element }i
    \quad\Longrightarrow\quad H(Y)\le\alpha\log|\mathcal S| .
\end{equation}
Elements refer to a specified finite ground set on which $\mathcal S$
is represented. Unused coordinates can be discarded before applying
the estimate.

\begin{theorem}\label{thm:transfer}
Under \eqref{eq:uniform}, every $0<u<(1-q)/\alpha$ satisfies
\[
             \tr(u)\ge
       \left(1-\alpha\max\left\{1,\frac{u}{1-q}\right\}\right) M .
\]
\end{theorem}
\begin{proof}
First suppose all omission probabilities $q_i$ of $Y$ are at least
$q$. Make $a$ independent copies $Y_j$ and, independently, an array
of bits $Z_{it}$ for $1\le t\le b$ with probability $q/q_i$ of zero,
all independent. Form the array of membership bits
\[
                         W_{jit}=Y_{ji}\lor Z_{it}.
\]
Its omission probabilities equal $q$. The array map commutes with
unions. Its image of $\mathcal S^a$ times the full mask cube is
union-closed, of size at most $|\mathcal S|^a2^{bn}$ for $n$ coordinates.
If the mask is known and has a zero somewhere for every coordinate,
one can read off every $Y_j$. The probability of a bad mask is at most
$n(1-q)^b$. By independence of mask and inputs,
\[
 (1-n(1-q)^b)aH(Y)\le H(W\mid Z)
    \le H(W)\le\alpha(a\log|\mathcal S|+bn\log 2).
\]
Divide by $a$ and let $a$ tend to infinity for fixed $b$, then let
$b$ tend to infinity. Thus \eqref{eq:uniform} extends to all laws
with omission probabilities at least $q$.

Now let $Y=X\setminus J(u)$, with projected family $\mathcal S$.
Put $t=\min\{1,(1-q)/u\}$. For each $a$, take a whole block of $a$
independent copies of $Y$ with probability $t$, and the all-empty
block otherwise. Its membership probabilities are at most $tu\le1-q$.
Its entropy is at least $taH(Y)$ by conditioning on the choice of
block. Its support is contained in $\mathcal S^a$ with one empty
block adjoined, still union-closed. Applying the extended estimate
gives
\[
                    taH(Y)\le\alpha\log(|\mathcal S|^a+1).
\]
Let $a$ tend to infinity after division by $a$. This block dilution
eliminates any cost of adjoining the empty set even for a family
originally lacking it. Now $H(Y)\le\alpha M/t$, proving the claim.
\end{proof}

\paragraph{Numerical application with an external input.}
Long \cite[Theorem 2]{long} reports \eqref{eq:uniform} with
\[
 q=0.59831950,\qquad
 \alpha=\frac{1.80655+271/2000000}
                  {1.80655+271/2000000+25\cdot10^{-8}} .
\]
Taking that computer-assisted estimate as an input,
Theorem~\ref{thm:transfer} gives a positive multiple of $\log m$
in conditional trace entropy for every fixed threshold below
$(1-q)/\alpha$, which exceeds $0.40168055558$ as stated in
\cite[Theorem 1]{long}. This numerical application is conditional on
the cited certificate-based estimate. No certificate is needed for
Theorems~\ref{thm:main}, \ref{thm:K} or \ref{thm:gold}.

\section{Imperfect closure under two and three inputs}\label{sec:approx}

The concentration argument distinguishes two uses of closure. The
first controls the entropy of a typical pair. The second controls
three inputs restricted to a common ball. In the spirit of approximate
union closure \cite{chase}, we separate the error probabilities for
these two operations.

In this section only, let $\F$ be an arbitrary family of $m\ge3$
distinct finite sets. Keep $Q$ uniform and let $\delta_j$ be the
probability that the union of $j$ independent $Q$-samples lies
outside $\F$. All quantities in \eqref{eq:KG} still make sense.
Let $d^+$ be the mean, for a uniform member of the original family,
of its coheight in the family of all nonempty finite unions of members.
The mean is taken over the original members only.

\begin{theorem}\label{thm:approx}
There is an absolute constant $C_1$ such that
\[
 K+\delta_2 M\ge
         (1-(4\delta_3)^{1/3})\log M-C_1 .
\]
Consequently
\[
 \tr(1/2+L/M)\ge
 (1-(4\delta_3)^{1/3})\log M-\delta_2 M-\rho d^+-2L-C_1 .
\]
\end{theorem}
\begin{proof}
All lower bounds in Lemma~\ref{lem:pair} still hold. For $j=2,3$,
let $Q_j$ give mass $1/2$ to $Q$ and mass $1/2$ uniformly to all
possible outside outputs of $j$ inputs. If none exist take $Q_j=Q$.
There are at most $m^j$ outside outputs. For any law $\nu$ of a
$j$-input union put $z=\nu(\F^c)$. The cross entropy bound gives
\begin{equation}\label{eq:imperfect}
 H(\nu)+D_{\rm KL}(\nu\Vert Q_j)
 =\E_\nu[-\log Q_j]\le M+\log 2+(j-1)Mz .
\end{equation}
This holds for the conditional input laws as well.

Write $B_0=K+1+\delta_2M$. For a restriction $A$ of mass $\alpha$,
one has $\alpha P_A(\F^c)\le\delta_2$. Using \eqref{eq:imperfect}
in the proof of Lemma~\ref{lem:tilt} gives
\begin{align*}
 &\E_Q[(W-M/2)\ind_A]+\alpha D_{\rm KL}(P_A\Vert Q_2)\\
 &\hspace{12mm}\le R+G+\tfrac{\alpha}{2}\log(1/\alpha)
                   +\alpha\log2+\delta_2 M.
\end{align*}
In particular both first moments in \eqref{eq:upper} and
\eqref{eq:lower} are at most $B_0$, using
$\log2+1/(2e)<1$.

Next take the two-cell partition of Lemma~\ref{lem:ball}. For each
ordered pair of cells subtract $\mathcal L$ from the right side of
\eqref{eq:imperfect} for that pair. These differences are nonnegative
and average at most $K+3\log2+\delta_2M\le3B_0$, because the outside
probabilities average to $\delta_2$. Thus
$\sum_i s_i e_i\ge M/2-3B_0/(2\alpha^2)$ on the ball.
For the three-input law on the ball the outside probability is at most
$\delta_3/\alpha^3$, by considering three unrestricted samples all
falling in the ball. Applying \eqref{eq:k} and \eqref{eq:imperfect}
gives
\[
 \sum_i s_i^2e_i\le (M+\log2)/3+R/\alpha^2
                            +2M\delta_3/(3\alpha^3).
\]
Subtract and use the distance bound from Lemma~\ref{lem:ball}.
For a ball of radius $tM$ this yields
\[
 \alpha\le 6t+\frac{18B_0}{M\alpha}
                 +\frac{4\delta_3}{\alpha^2}
 \quad\Longrightarrow\quad
 \alpha\le6t+\sqrt{18B_0/M}+(4\delta_3)^{1/3}.
\]
Indeed if the last bound failed, each fraction would be below
the corresponding root on the right.

For clarity, assume $K+\delta_2 M\le\log M$, since otherwise the
claim is automatic. We may take $M$ sufficiently large.
The proof of \eqref{eq:antic} now gives the bound
\[
 P\{D\le tM\}\le24t+\sqrt{18B_0/M}+(4\delta_3)^{1/3}
                             +2B_0/(tM).
\]
Use the same cutoff $B=\{D>\sqrt M\}$ on $\F$ and $A=\F\setminus B$.
Extend the test function $f=\log(1+D\ind_B)$ by zero outside $\F$.
The revised tilt bound gives
$u+\alpha D_{\rm KL}(P_A\Vert Q_2)\le B_0$
for $u=\E_Q[D\ind_B]$, and $1-\alpha\le B_0/\sqrt M$.
Integrating the last probability bound exactly as for
\eqref{eq:integral}, with an additional $\delta_2$ at every level
for outside outputs, gives
\[
 \E_P[\log M-f]\le O(1)+((4\delta_3)^{1/3}+\delta_2)\log M .
\]
The terms involving $B_0$ are bounded because $B_0\le1+\log M$,
and $\delta_2\log M$ is bounded as well. Since
$\E_{Q_2}e^f\le1+u$, the same divergence test and cancellation of
$\log(1+u)$ prove the first bound.

Finally, the successive unions of compatible members used in
Lemma~\ref{lem:scan} belong to the generated union-closed family.
Their strict decreases are bounded by the coheight there.
Thus $R\le\rho d^+$. Ordering the retained block last proves
the conditional trace bound.
\end{proof}

For instance, if $\delta_2=o(\log M/M)$, $\delta_3=o(1)$ and
$d^+\le(1/\rho-\varepsilon)\log M$ for fixed $\varepsilon>0$,
there are again arbitrarily many distinct strict majorities as
$m\to\infty$. A bound on the pair error alone would not justify
substituting the same number for the triple error. The first union
of two uniform members can have a highly nonuniform law.

\section{Tests of the hypotheses and further consequences}

\subsection{The asymptotic half-frequency range}

Let $p_{(k)}$ be the $k$th largest frequency, for $1\le k\le |U|$.
Reveal the $k-1$ most frequent coordinates last and put $H_*$ equal
to their conditional entropy given all others. Then
$H_*\le(k-1)\log 2$. In the remaining coordinates,
$q_i\ge1-p_{(k)}$. Lemma~\ref{lem:pair} therefore gives
\[
 M\ge 2(1-p_{(k)})(M-H_*)-R.
\]
Whenever $(k-1)\log 2<M$, this implies
\[
 p_{(k)}\ge\frac12-
 \frac{\rho d+(k-1)\log 2}{2(M-(k-1)\log 2)}.
\]
Thus the asymptotic lower bound in Das and Wu's Conjecture 4.2 holds
for $d=o(\log m)$, even with $k=o(\log m)$. This weaker conclusion
about the margin holds in a wider range of coheights than the strict
majority result. It uses only the independent comparison and the scan.

\subsection{Families with a small mean and long chains}

Let $U=\{1,\ldots,n\}$ and include $U$, all complements of singletons,
and all $U\setminus\{1,\ldots,j\}$ with
$2\le j\le\lfloor\sqrt n\rfloor$. The last members form a chain.
A union with a complement of a singleton gives that complement or $U$,
so the family is union-closed. Each complement of a singleton has
coheight one. The chain contributes at most $n$ to the sum of all
coheights since each coheight is at most the number of omitted points.
Thus $d\le2$, although the longest chain grows without bound.
Corollary~\ref{cor:count} applies without modifying the family.

\subsection{Using a small loss when the mean is large}

Extend the same chain through $j=n-1$ for $n\ge3$. There are
$m=2n-1$ members. For a member missing the first $j$ points the
coheight is exactly $j$, so $d$ grows linearly in $n$.
For the descending coordinate order, a chain member first omits
$j$ and then $j-1$. The prefix through this second omission determines
it uniquely. At a fixed point $i$ at most three members can give
an undecided omission, namely the complement of $\{i\}$ and the chain
members with $j=i$ or $j=i+1$. Hence $\sum_i r_i^2\le9n/m^2$.
For an arbitrary order Theorem~\ref{thm:K} implies
\begin{equation}\label{eq:order}
 H(X\cap J(1/2+L/M))\ge\log M-C-R-2L,
\end{equation}
since the sum of $h_i$ over the selected coordinates is at most their
joint entropy. The small value of $R$ thus gives an unconditional
trace estimate here.

The order qualification matters. To conclude a bound on the
\emph{conditional} trace by the same argument one must control
the loss when the other coordinates are revealed first.
The coheight estimate in Theorem~\ref{thm:main} works in every order.
For the present example one can alternatively exploit the mass of
the first layer to get a more precise estimate.

\begin{proposition}\label{prop:layers}
Put $\alpha_j=Q\{c(X)\le j\}$ and let $b_j=\alpha_j^2-\alpha_j/m$.
Then for every integer $j\ge1$,
\[
               K\ge b_j\log(1/\alpha_{j-1})-\log 2.
\]
If at least a fraction $\beta$ of the members have coheight at most
one, then $K\ge(\beta^2-1/m)M-\log 2$.
\end{proposition}
\begin{proof}
Two distinct members of coheight at most $j$ have union strictly
containing at least one of them. Extend a chain from their union
downwards by that member to see that its coheight is at most $j-1$.
The probability of the indicated ordered pairs is $b_j$.
For any event of probabilities $p$ and $q>0$ under $P$ and $Q$,
respectively, the log-sum inequality gives
$D_{\rm KL}(P\Vert Q)\ge p\log(1/q)-h(p)$.
This also holds for $q=1$. Apply it to the layer through $j-1$ and
use $h(p)\le\log 2$. Finally $\alpha_0=1/m$.
\end{proof}

In the extended chain example $\beta=1/2$ is admissible.
Using this estimate in place of \eqref{eq:K} in the proof of
\eqref{eq:order} gives a lower bound of order $\log m$ for the
unconditional trace at fixed $L$.

\subsection{Products and the role of coordinates near one half}

For two families on disjoint grounds let their product consist of
all unions of one member from each. The product of uniform laws is
uniform. Coheights add because any strict step increases at least one
factor, and chains of maximum length in the two factors can be run
in succession. At a fixed threshold $u$ the conditional trace entropy
also adds, by independence. For any interleaving preserving the orders
of the two factors, the input histories in the other factor do not
alter a forecast. Hence $R,G$ and $K$ add exactly.

For a Boolean cube on $n$ coordinates every frequency equals one half,
$d=n/2$, $G=0$, and $R=n\|\phi(1/2)\|^2$ in every order.
Thus the strict threshold cannot hold for unrestricted families.
Taking a product with a cube adds $n\log 2$ to $M$ but contributes
nothing to the conditional trace at any threshold at least one half.
These products also explain why a bound on $R$ for one factor cannot
simply be assumed for its powers.

Finally, the score $W$ need not distinguish individual members.
Two different members of a Boolean cube have identical scores
whenever their cardinalities agree. The proof of Lemma~\ref{lem:ball} controls their disagreement
weight without assuming that a scalar score identifies a row. The estimates leave open whether the $\log\log m$ scale in
Theorem~\ref{thm:main} can be increased for general families of
bounded mean coheight.

\end{document}